\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=0.92in,vmargin=0.82in,letterpaper]{geometry}
\usepackage{graphicx,xcolor,caption,fancyhdr,placeins,needspace}
\definecolor{ink}{HTML}{1F303A}
\definecolor{quiet}{HTML}{52646B}
\definecolor{accent}{HTML}{176966}
\usepackage[hidelinks]{hyperref}
\makeatletter
\def\@maketitle{%
  \vspace*{2pt}\noindent{\color{accent}\rule{32pt}{1.3pt}}\par\nobreak\vskip 10pt
  \noindent\parbox{.80\linewidth}{\raggedright\Large\bfseries\color{ink}\@title\par}\nobreak\vskip 10pt
  \noindent{\begin{tabular}{@{}l@{}}\@author\end{tabular}}\par\vskip 12pt}
\makeatother
\renewenvironment{abstract}
  {\begin{list}{}{\setlength{\leftmargin}{0pt}\setlength{\rightmargin}{0pt}}\item\small
    \noindent\textbf{\color{accent}Abstract.}\enspace\ignorespaces}
  {\end{list}}
\hypersetup{pdftitle={Overcounting dissipation from Gaussian spectra of additive-noise diffusions},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\G}{\mathcal G}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\rot}{\operatorname{Rot}}
\newcommand{\tr}{\operatorname{tr}}

\numberwithin{equation}{section}
\title{Overcounting dissipation from Gaussian spectra of additive-noise diffusions}
\author{Mark Gladden - Astra 6.2\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Replacing a stationary trajectory by a Gaussian process with the same covariance need not lower its entropy production. We prove that the overestimate is unbounded even when the entire observed state consists of the two position coordinates of a diffusion on one fixed disk, with smooth drift and fixed positive isotropic diffusivity. A radial conservative force concentrates an adjustable fraction of the stationary mass near a rotating circle and the rest near the origin. A charge-one spectral measure retains that fraction in the covariance amplitude, but the Gaussian rate cancels it. An explicit finite disk model has a certified ratio greater than 16.0474. A sextic potential and a linear rotational drive give a boundary-free planar realization. Separately, for uniform reflected motion in a thin tube around a harmonic orbit with linear rotational drift, we prove that the ratio converges to twice the number of harmonic pairs, without rare occupancy. These are results about a specific Gaussian functional of exact covariances, not about every correlation-based bound.
\end{abstract}

\section{One rotating phase and two different path laws}
Imagine observing a driven Brownian phase through its cosine and sine. Together the two signals determine the phase, including its direction of travel. Their covariance is also that of a linear Gaussian oscillator whose trajectories fluctuate in radius. Which of these two path laws is compared with its time reversal matters. Even for the unit circle their entropy production rates differ by a factor of two.

We take all coordinates to be even under time reversal. For a centered stationary real vector $X$ write $C(t)=\E[X_tX_0^{\mathsf T}]$ and $S(\nu)=\int_{\R}e^{-i\nu t}C(t)\dd t$. The Gaussian spectral rate in dimension $d$ is
\begin{equation}\label{eq:G}
 \G[S]=\frac1{4\pi}\int_{\R}
 \big\{\tr[S(-\nu)^{-1}S(\nu)]-d\big\}\dd\nu .
\end{equation}
All spectra to which we apply this formula are positive definite almost everywhere. Reversal conjugates the spectrum and preserves its determinant. Thus the log-determinant term in the Gaussian relative entropy vanishes. For the stationary Gaussian comparator, under the usual spectral entropy-rate hypotheses, \eqref{eq:G} measures path irreversibility \cite{seara}. We use the integral itself for non-Gaussian $X$. Replacing a law by its covariance-matched Gaussian is not the operation of applying the same observation map to two path laws. Data processing for actual paths does not identify the two operations.

Let $J(x_1,x_2)=(-x_2,x_1)$ and fix $D>0$, $\omega\ne0$. In units $k_B=1$, let $\sigma$ denote the stationary path entropy production per unit time, keeping the drive fixed on reversal. Our first result requires neither a nonlinear readout nor a degenerating microscopic noise matrix.
\begin{theorem}[Fixed disk]\label{th:disk}
Fix $L>1$. For each $0<\alpha<1$ there are smooth positive radial densities $\rho_{\kappa,\alpha}$ on the closed disk of radius $L$ such that the stationary normally reflected diffusion with drift $D\nabla\log\rho_{\kappa,\alpha}+\omega Jx$ and noise $\sqrt{2D}\dd W$ satisfies
\begin{equation}\label{eq:disklim}
 \lim_{\kappa\to\infty}\sigma_{\kappa,\alpha}=\frac{\alpha\omega^2}{D},
 \qquad
 \lim_{\kappa\to\infty}\G[S_{\kappa,\alpha}]=\frac{2\omega^2}{D}.
\end{equation}
Here $S$ is the spectrum of both raw position coordinates. The disk, diffusivity and rotational drive are fixed; the conservative drift varies with the density. Each finite model is ergodic and both rates are positive and finite. Thus for every $B<\infty$ a finite model on this same disk satisfies $\G[S]> B\sigma$.
\end{theorem}

For example, $D=\omega=1$, $L=2$ admits a finite witness with $\G/\sigma>16.0474$ (Section~\ref{sec:cert}). No sequence holds a prescribed nonzero covariance fixed as $\alpha$ varies. The underlying angular signal has increasingly small stationary weight. In contrast, one can dispense with a rarely occupied region and with the conservative force by changing the domain. Our second main result gives a limiting ratio $2m$ for $m$ harmonic pairs observed as Cartesian positions in dimension $2m$ (Section~\ref{sec:tube}). The tubes lie in balls of uniformly bounded radius, but the tube widths need not be uniform in $m$. Section~\ref{sec:plane} replaces walls by potentials and distinguishes the planar polynomial realization from a higher-dimensional phase-locking construction.

Figure~\ref{fig:mechanisms} contrasts the two mechanisms. In one case the ring can be rarely occupied; in the other the observed harmonics are always present but encode just one phase.
\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/mechanisms.pdf}
\caption{\textbf{Two ways to overcount one rotating phase.} Schematic, not sample paths or density estimates. A (left): in the stiff-disk limit the center carries mass $1-\alpha$ and the unit ring carries mass $\alpha$. B (right): the three angles are tied to one underlying angle, not three independent drives. The limiting ratios shown concern separate models (Theorems~\ref{th:disk} and~\ref{th:tube}).}\label{fig:mechanisms}
\end{figure}

The functional and its proposed nonlinear lower-bound interpretation are distinct statements in Seara, Machta and Murrell \cite{seara}. Evidence Press \cite{EP} reports counterexamples for a prescribed covariance using rare cycles and state-dependent diffusivity. Rare oscillatory sectors also occur in Shiraishi's counterexample to a different spectral bound, formulated in terms of a generator eigenvalue \cite{shiraishi}. We do not claim a new intermittency principle or the unrestricted failure of Gaussian minimization. The issue here is which counterexamples survive restrictions on the physical coordinates, dimension, noise and forces. Raux, Maier and Seifert \cite{raux} treat a driven ring using correlation inequalities that are not Gaussian replacement. Errors from an approximate stationary density, as in optical matter \cite{chen}, are also distinct: our computation uses the exact stationary covariance of a specified process.

\section{Rotation, stationary current and spectral measures}\label{sec:methods}
We first collect a calculation used for both mechanisms. Let $A$ be a real skew-symmetric matrix whose rotations $e^{sA}$ preserve the domain, its reflecting boundary if present, and a smooth equilibrium density $\rho$. The generator of the driven diffusion on functions is
\begin{equation}\label{eq:gen}
 \mathcal L = -H+\omega T,\qquad
 H=-D\rho^{-1}\nabla\!\cdot(\rho\nabla),\qquad
 T=(Ax)\cdot\nabla .
\end{equation}
The positive Neumann operator $H$ has form $D\int|\nabla f|^2\rho\dd x$. Rotation preserves the form, so its unitary group commutes with $H$. The stationary current is $\rho\omega Ax$: it is divergence free, with no normal flow at the wall. The reverse stationary drift is $D\nabla\log\rho-\omega Ax$ with the same reflection. Equivalently by the diffusion current formula, or by the relative entropy of the two drifts differing by $2\omega Ax$ at diffusion matrix $2DI$,
\begin{equation}\label{eq:sigma}
 \sigma=\frac{\omega^2}{D}\int |Ax|^2\rho(x)\dd x .
\end{equation}
There is no moving boundary or reversed magnetic protocol. A physical device used to implement a constraint could have losses not modeled by \eqref{eq:gen}.

A function $z$ of charge $j$ obeys $z(e^{sA}x)=e^{ijs}z(x)$. For $j>0$, rotation invariance makes $\E[z_tz_0]=0$. Distinct positive charges have zero cross-covariances, also after conjugation on one side. Let $\mu_z(E)=\langle z,{\bf1}_E(H)z\rangle_\rho$, with the Hilbert inner product conjugate linear on the left. If $b=j\omega$, then
\begin{equation}\label{eq:charge}
 \E[z_t\overline{z_0}]=e^{ibt}\int_0^\infty e^{-\lambda |t|}\dd\mu_z(\lambda).
\end{equation}
For $t\ge0$ this follows by commuting the semigroups. Negative times follow by stationarity. The real and imaginary parts form a real pair with covariance one half the Laplace transform in \eqref{eq:charge} times the planar rotation $\rot(bt)$, where $\rot(\phi)=e^{\phi J}$. Put
\[
 K_s(\lambda)=\frac{\lambda}{\lambda^2+s^2},\qquad
 h(s)=\int K_s(\lambda)\dd\mu_z(\lambda).
\]
For support bounded away from zero, Fourier transformation in the two circular polarizations gives the eigenvalues $p=h(\nu-b)$ and $q=h(\nu+b)$. The two swap under frequency reversal. The pair's contribution is therefore
\begin{equation}\label{eq:pair}
 \G_b(\mu_z)=\frac1{2\pi}\int_0^\infty
 \Phi_b(\nu)\dd\nu,\qquad \Phi_b(\nu)=\frac{(p-q)^2}{pq}.
\end{equation}
In particular mass rescaling of $\mu_z$ does not change \eqref{eq:pair}.

\begin{lemma}[A uniform frequency bound]\label{lm:bound}
If a nonzero finite positive measure has support in $[\ell,\infty)$ for $\ell>0$, then
\begin{equation}\label{eq:envelope}
 0\le\Phi_b(\nu)\le
 \frac{16 b^2\nu^2}
 {\big[\ell^2+(\nu-|b|)^2\big]\big[\ell^2+(\nu+|b|)^2\big]} .
\end{equation}
If $\mu_n\Rightarrow c\delta_a$ as finite measures for $c,a>0$ and the same $\ell>0$ works throughout, then $\G_b(\mu_n)\to 2b^2/a$. If the same weak convergence holds without a common gap, then $\liminf\G_b(\mu_n)\ge 2b^2/a$ for individually gapped measures.
\end{lemma}
\begin{proof}
It suffices to take $b,\nu\ge0$. The ratio $p/q$ is the weighted average of $(\lambda^2+(\nu+b)^2)/(\lambda^2+(\nu-b)^2)$ with positive weights $K_{\nu+b}(\lambda)\dd\mu$. Each ratio is at least one and is maximized at $\ell$. Substitution in the increasing function $u\mapsto (u-1)^2/u$ proves \eqref{eq:envelope}. Its tail is $O(\nu^{-2})$ even if $\ell$ is replaced there by zero. With a common gap the kernels are bounded continuous on the common support, and dominated convergence applies. Without it they are still bounded continuous for $s\ne0$, so Fatou on frequencies other than $|b|$ suffices. For mass $c\delta_a$ the comparator is a stationary planar Ornstein--Uhlenbeck (OU) process with drift $-ax+bJx$ and covariance $(c/2)I$. Its diffusivity is $ac/2$ and its mean squared radius is $c$. Formula \eqref{eq:sigma} gives $2b^2/a$, equivalently the integral of \eqref{eq:envelope} with $\ell=a$ and equality.
\end{proof}

On a rotation-invariant bounded domain the sector itself has a simple uniform gap. Indeed $Tf=ijf$ gives, first on a smooth core and then by form closure,
\begin{equation}\label{eq:gap}
 D\int|\nabla f|^2\rho\dd x \ge \frac{Dj^2}{\sup |Ax|^2}\int |f|^2\rho\dd x .
\end{equation}
One can use this gap even if a slow radial transition makes the full mixing time arbitrarily large.

\section{Rare occupation in two raw coordinates}
\begin{proof}[Proof of Theorem~\ref{th:disk}]
Put $y=|x|^2$. Under a radial area density $p(y)/\pi$ in the plane the density of $y$ is $p(y)$. On $0\le y\le L^2$ normalize
\begin{equation}\label{eq:mix}
 p_c(y)=\frac{e^{-\kappa y}}{Z_c},\qquad
 p_r(y)=\frac{e^{-\kappa(y-1)^2}}{Z_r},\qquad
 \pi\rho_{\kappa,\alpha}(x)=(1-\alpha)p_c(y)+\alpha p_r(y).
\end{equation}
The decomposition in \eqref{eq:mix} defines a single smooth density and one force field. It does not introduce a latent variable in the stochastic dynamics. The domain is connected, the diffusion is uniformly elliptic and the density is strictly positive on the closed disk for finite $\kappa$. The stationary diffusion is ergodic, for example by the Neumann form and ellipticity. As $\kappa\to\infty$, $p_c\dd y\Rightarrow\delta_0$ and $p_r\dd y\Rightarrow\delta_1$ by concentration of their normalizing integrals. Consequently $\E r^2\to\alpha$, which proves the first limit in \eqref{eq:disklim} by \eqref{eq:sigma}.

To identify a decay rate, choose a smooth radial cutoff $\chi$, equal to one in a neighborhood of $1$ and zero near $0$ and $L$. Let $z=x_1+ix_2$ and $F=\chi(r)e^{i\theta}$. Then $\|z-F\|_{L^2(\rho)}\to0$ and $\|F\|^2\to\alpha$. The cutoff belongs to the Neumann operator domain. Direct differentiation gives
\begin{equation}\label{eq:cut}
 (H-D)F=-D e^{i\theta}
 \left[\chi''+(r^{-1}+\partial_r\log\rho)\chi'+(1-r^{-2})\chi\right].
\end{equation}
Near the circle only the last term remains and its squared integral tends to zero. The logarithmic derivative is a convex combination of those of the two components and is $O(\kappa)$ on the fixed support of the derivatives. There both components have exponentially small mass, up to powers of $\kappa$ from normalization. Hence $\|(H-D)F\|\to0$.

The spectral theorem gives $\int(\lambda-D)^2\dd\mu_F=\|(H-D)F\|^2$. It follows that $\mu_F\Rightarrow\alpha\delta_D$. For any bounded Borel function $k$, the difference between its integrals against $\mu_z$ and $\mu_F$ is bounded by $\|k\|_\infty\|z-F\|(\|z\|+\|F\|)$. Thus $\mu_z$ has the same limit. The sector gap \eqref{eq:gap} is at least $D/L^2$. Lemma~\ref{lm:bound} proves the second limit, including the high-frequency tail. Each pair integrand is strictly positive for $\nu>0$ and $\omega\ne0$ and has finite integral. Choosing $2/\alpha>B$ first and then finite large $\kappa$ proves the last assertion.
\end{proof}

Near the origin the raw observation is small, and it is this fact, rather than dissipation in crossing between wells, that makes the comparison work. Most of the limiting charge-one covariance comes from the circle. Multiplying its amplitude by $\alpha$ leaves the ratio of the two circular spectral eigenvalues unchanged. The current cost \eqref{eq:sigma}, by contrast, is an ordinary occupation-weighted expectation. One can instead prescribe a positive limiting cost $s_0$ by setting $\omega=(Ds_0/\alpha)^{1/2}$ at fixed $\alpha$ before the stiffness limit. A large overcount at that cost requires an increasing drive as $\alpha$ decreases.
\section{A finite certificate on the disk}\label{sec:cert}
The proof above separates choosing an occupation weight from choosing a stiffness. To give a check that does not depend on extrapolating a numerical spectrum, we exhibit finite values for both choices.
\begin{prop}\label{prop:diskcert}
For \eqref{eq:mix} on $r\le2$ take $D=\omega=1$, $\alpha=1/10$ and $K=\kappa=10^{12}$. Then
\[
 \G[S]\ \ge\ \frac{1283795160230163}{800000000000000},
 \qquad
 \sigma\le\frac{50000000001}{500000000000},
 \qquad
 \frac{\G[S]}{\sigma}>16.04743950 .
\]
\end{prop}
\begin{proof}
We give details of both the continuum error and the rational frequency sum. Take $P(u)=6u^5-15u^4+10u^3$ on $[0,1]$. Choose $\chi$ zero up to $1/2$, rising as $P(4r-2)$ to one at $3/4$, one up to $5/4$, then falling as $P(6-4r)$ to zero at $3/2$. This $C^2$ cutoff has $0\le\chi\le1$, $|\chi'|\le15/2$ and $|\chi''|<100$, by differentiation: $P'(u)=30u^2(1-u)^2$ and the two interior extrema of $16P''$ have absolute value $160/\sqrt{3}<100$. In estimating the expectations under $p_c,p_r$ separately, call $r<1/2$ good for the center and $3/4\le r\le5/4$ good for the ring. Put $c=49/256$ and $E=(10/(cK))^{10}$. The sum of the probabilities of the two bad sets under their respective components is at most $16K E$. Indeed the center tail is at most $2e^{-K/4}$. On the bad ring set $|y-1|\ge7/16$, and $Z_r\ge 1/\sqrt K$ by integrating $1-u^2$ for $|u|\le1$ in $u=\sqrt K(y-1)$. The ring tail is thus bounded by $4\sqrt K e^{-cK}$. Finally $e^{-cK}\le 10!/(cK)^{10}\le E$.

On the good center $F=0$ and $\E_c r^2\le1/K$. On the good ring, $|r-1|\le|y-1|$ and $|r^{-2}-1|\le(16/9)|y-1|$. Extending the Gaussian second moment integral to the line gives $\E_r(y-1)^2\le\sqrt\pi/(2K)<1/K$. Everywhere $|z-F|=|r-\chi(r)|\le2$. On the support of $\chi'$ the logarithmic derivative has magnitude at most $7.5K$ (use $2rK\max(1,2|r^2-1|)$). The derivative terms are bounded by $100+(2+7.5K)(15/2)$ and $|(1-r^{-2})\chi|\le3$; thus the magnitude in \eqref{eq:cut} is at most $70K$ everywhere, is zero on the good center, and is at most $(16/9)|y-1|$ on the good ring. These estimates give, with ample slack at the specified $K$,
\begin{align*}
 \|z-F\|^2 &\le 1/K+64K E\le9/K,\\
 \|(H-1)F\|^2 &\le4/K+(70K)^2\,16K E\le16/K,\\
 |\,\|F\|^2-\alpha\,| &\le16K E\le1/K.
\end{align*}
The exact center mean is bounded by $1/K$. The ring mean is $1+(e^{-K}-e^{-9K})/(2KZ_r)\le1+1/K$, so $\sigma\le \alpha+2/K$.

The charge gap is $1/4$. For all frequencies the kernel $K_s$ is bounded by $4$ and its Lipschitz constant on this spectral half-line is at most $16$, since $|K_s'(\lambda)|=|s^2-\lambda^2|/(\lambda^2+s^2)^2\le\lambda^{-2}$. Using $\|z\|\le2$, $\|F\|\le1$, the comparison of vector states followed by Cauchy--Schwarz gives
\begin{align}
 \left|h(s)-\frac{\alpha}{1+s^2}\right|
 &\le4(\|z\|+\|F\|)\|z-F\|
       +16\|F\|\|(H-1)F\|+|\|F\|^2-\alpha|\notag\\
 &\le 100/10^6+1/K=:\delta .\label{eq:finerr}
\end{align}
There is no spatial discretization in this bound.

To describe the entire rational calculation, set $h_0=1/200$, $M=10^{12}$. For $i=0,\ldots,1999$ let $u=ih_0$, $v=u+h_0$ and form
\begin{equation}\label{eq:bins}
 P_i=\frac{\alpha}{1+\max(|u-1|,|v-1|)^2}-\delta,
 \qquad Q_i=\frac{\alpha}{1+(u+1)^2}+\delta .
\end{equation}
If $P_i>Q_i$, put $T_i=\lfloor M(P_i-Q_i)^2/(P_i Q_i)\rfloor$. Otherwise put $T_i=0$. By \eqref{eq:finerr}, $p\ge P_i$, $q\le Q_i$ throughout the bin. Monotonicity in $p/q$ where $p/q\ge1$ makes $T_i/M$ a lower bound. Discard frequencies above ten and use $1/(2\pi)>7/44$. The enclosed rational-arithmetic script evaluates the integer sum in \eqref{eq:bins} and yields
\[
 (7/44)(h_0/M)\sum_i T_i
    =1283795160230163/800000000000000.
\]
Precisely 1,999 bins contribute. Dividing the lower bound by the stated upper bound on $\sigma$ gives $61133102868103/3809523809600$, which exceeds the displayed decimal. All bin comparisons and floors are rational. Figure~\ref{fig:certificate} displays the certified summands, not a numerical spectrum. The parameter $K$ is chosen for simple error bounds and is not an estimate of the stiffness needed in practice.
\end{proof}

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/certificate.pdf}
\caption{\textbf{A continuum lower bound from rational bins.} Bin $i$ has height $(7/44)\,T_i/M$ and width $1/200$. Its area bounds that bin's contribution from below. The displayed decimal truncates the exact lower sum given in Proposition~\ref{prop:diskcert}. The certificate discards the positive-frequency tail above ten.}\label{fig:certificate}
\end{figure}
\FloatBarrier

\section{Harmonic redundancy without rare occupancy}\label{sec:tube}
There is another reason why a Gaussian comparison can multiply an entropy rate. For a uniform phase satisfying $\mathrm d\theta=\omega\dd t+\sqrt{2q}\dd W$ on the circle, observe the complex positions
\[
 \Gamma_j(\theta)=R_je^{ij\theta},\qquad j=1,\ldots,m,\qquad R_j>0 .
\]
The phase path and the observation path determine each other because the first component is injective on the circle. Their actual forward-versus-reversed path entropy rate is $\omega^2/q$. On the other hand each charge gives the measure $R_j^2\delta_{qj^2}$ shifted by $j\omega$ in \eqref{eq:pair}. Distinct charges are uncorrelated, and for the Gaussian comparator this makes their paths independent. Hence
\begin{equation}\label{eq:harm}
 \G[S_\Gamma]=\sum_{j=1}^m\frac{2(j\omega)^2}{qj^2}=2m\,\frac{\omega^2}{q}.
\end{equation}
The spectral matrix is full rank even though the trajectories satisfy exact nonlinear constraints. For $m=R_1=1$, the squared radius of the actual coordinate is identically one. For the centered isotropic Gaussian comparator the squared radius has mean one but second moment two. This phase example by itself is not a diffusion with nonsingular Cartesian noise.

\begin{theorem}[Uniform tubes with pure linear drive]\label{th:tube}
In $\R^{2m}=\C^m$ put $A=\operatorname{diag}(J,2J,\ldots,mJ)$ and $g=\sum_{j=1}^m j^2R_j^2$. Let $\Omega_\varepsilon$ be the open radius-$\varepsilon$ distance tube about $\Gamma(S^1)$, with normal reflection, uniform stationary volume, generator $D\Delta+\omega(Ax)\cdot\nabla$, and all positions observed. Then
\[
 \lim_{\varepsilon\downarrow0}\sigma_\varepsilon=\omega^2 g/D,
 \qquad \lim_{\varepsilon\downarrow0}\G[S_\varepsilon]/\sigma_\varepsilon=2m .
\]
With $R_j=1/(j\sqrt m)$ the limiting true rate is independent of $m$ and every sufficiently thin tube lies in a ball in $\R^{2m}$ of radius $2$, independent of $m$.
\end{theorem}
\begin{proof}
For each fixed $m$ the smooth embedded closed orbit has positive tubular radius. Below it the nearest-point projection $x\mapsto\Gamma(\theta(x))$ is smooth (the angle is understood modulo $2\pi$) and rotation equivariant. Rotation preserves the tube, with $Ax$ tangent to its boundary. The stationary measure and current follow from \eqref{eq:gen} and uniqueness from ellipticity. Since $A\Gamma=\Gamma'$ and $|\Gamma'|^2=g$ everywhere, $|Ax|^2\to g$ uniformly in the shrinking tube. This gives the entropy limit.

Fix one charge $j$ and let $F_j=R_j e^{ij\theta(x)}$. Its squared norm is $R_j^2$. At the curve the differential of the nearest-point projection is tangent projection, so $\nabla\theta=\Gamma'/g$ there. Smoothness in a fixed closed tubular neighborhood gives $|\nabla\theta|^2\to1/g$ uniformly as the tube shrinks. The form mean and the sector spectral lower bound consequently obey
\[
 \frac{1}{R_j^2}\int\lambda\dd\mu_{F_j}
   =Dj^2\int|\nabla\theta|^2\dd\rho_\varepsilon \longrightarrow a_j:=Dj^2/g,
 \qquad
 \ell_{\varepsilon,j}=Dj^2/\sup_{\Omega_\varepsilon}|Ax|^2\longrightarrow a_j .
\]
Here $\dd\rho_\varepsilon$ denotes normalized volume. The distinction between operator and form domains is useful: only first derivatives of $F_j$ are used. By \eqref{eq:gap} its measure is supported above $\ell_{\varepsilon,j}$. The expectation of $\lambda-\ell_{\varepsilon,j}$ under its normalized measure tends to zero. Markov's inequality gives convergence to the single atom $a_j$. The actual Cartesian pair represented by $z_j=x_{2j-1}+ix_{2j}$ differs in sup norm from $F_j$ by at most $\varepsilon$, so $\mu_{z_j}\Rightarrow R_j^2\delta_{a_j}$. The positive lower bounds can be chosen uniformly in sufficiently small $\varepsilon$ for fixed $j,m$. Lemma~\ref{lm:bound} gives the limit of each Gaussian pair rate, $2(j\omega)^2/a_j=2\omega^2g/D$. Summing the finite set of independent Gaussian blocks proves the assertion. Finally, the displayed radii give $g=1$ and $\sum R_j^2\le1$.
\end{proof}
Unlike a finite-time tube approximation, this argument handles a frequency integral of inverse spectra. No patching of a diffusion convergence theorem about a closed curve is required. Reflected thin-domain limit theorems such as \cite{tube} concern a related but different step.

\subsection{Two checks in an annulus}
For one harmonic, take a fixed reflecting annulus $r_-<r<r_+$ containing $R$ and add the radial drift $-\kappa(r-R)e_r$. The area density is proportional to $e^{-\kappa(r-R)^2/(2D)}$, so the radial law has the extra Jacobian $r$. For $t\geq0$, given the radial path, the Brownian part of the angular increment is Gaussian of variance $2D\int_0^t r_s^{-2}\dd s$ (use independent radial and tangential Brownian drivers). In \eqref{eq:charge} the Laplace transform is therefore
\[
 \E\left[r_0 r_t\exp\left(-D\int_0^t r_s^{-2}\dd s\right)\right].
\]
As $\kappa$ grows, $r\to R$ in stationary $L^1$. Boundedness, stationarity and the Lipschitz property of $r^{-2}$ on the annulus give convergence at each $t$ to $R^2e^{-Dt/R^2}$. The transform is bounded by $r_+^2e^{-Dt/r_+^2}$, which gives pointwise Fourier convergence. The sector gap is at least $D/r_+^2$, so \eqref{eq:envelope} also dominates the entropy integral. The ratio tends to two, without shrinking the walls.

There is a finite lower bound even without the radial force. In $1-\varepsilon<r<1+\varepsilon$ with $D=\omega=1$ and uniform volume, $\sigma=1+\varepsilon^2$ by direct integration. Put $F=e^{i\theta}$, $\ell=(1+\varepsilon)^{-2}$ and $u=(1-\varepsilon)^{-2}$. Its unit spectral measure is supported above $\ell$ and has mean $\E r^{-2}\le u$. Since $|\lambda-1|\le\lambda+1-2\ell$ on this support and $\|z-F\|\le\varepsilon$, the uniform error from replacing $h(s)$ by $1/(1+s^2)$ is at most
\[
 \delta_\varepsilon=(u+1-2\ell)/\ell^2+\varepsilon(2+\varepsilon)/\ell .
\]
Use \eqref{eq:bins} with unit amplitude and this error. At $\varepsilon=1/1000$ the enclosed annulus script evaluates the 2,000 rational bins and gives
\[
 \G\ \ge\ \frac{420107800296093}{352000000000000}>1.19348,
 \qquad \sigma=1.000001.
\] Thus $\G/\sigma\ge420107800296093/352000352000000>1.19348$. This certificate uses only linear rotational drift in a thin annulus, not the stiff conservative drift in the center--ring disk.

\section{Confinement without walls}\label{sec:plane}
We next keep both raw coordinates and constant additive noise while replacing the reflecting disk by $\R^2$. The stationary current is still the linear rotation. The proof of the disk theorem can lose its uniform charge gap on an unbounded domain, so here we claim a lower limit rather than equality.

\begin{theorem}[Planar potentials]\label{th:plane}
For $D>0$, $\omega\ne0$ and $0<\alpha<1$, either of the following full-plane stationary diffusions with drift $-\nabla V+\omega Jx$ and diffusivity $D$ has
\begin{equation}\label{eq:plane}
 \sigma\longrightarrow\alpha\omega^2/D,\qquad
 \liminf_{\kappa\to\infty}\frac{\G[S]}{\sigma}\ge\frac2\alpha .
\end{equation}
In the first family $V=-D\log\rho$ with \eqref{eq:mix} normalized on $0\le y<\infty$. In the second,
\begin{equation}\label{eq:sextic}
 V=D\{\kappa y(y-1)^2+t_\kappa y\},\qquad
 t_\kappa=\tfrac12\log\kappa+\log[\sqrt\pi(1-\alpha)/\alpha],
 \qquad y=|x|^2 .
\end{equation}
In particular arbitrary overcount is possible with a potential of fixed degree six and a drift of degree five. Both rates are finite for each fixed member.
\end{theorem}
\begin{proof}
For the mixture, the normalized center component has exponential $y$-law of rate $\kappa$ and the ring component is a truncated Gaussian about $1$. For $\kappa\ge1$ all fixed polynomial moments of $r$ are bounded uniformly in $\kappa,\alpha$, by scaling the component integrals (the ring normalization is bounded below by a constant times $\kappa^{-1/2}$). Component mass and second-moment convergence follow. For fixed parameters the area density is bounded above and below by positive constant multiples of $e^{-\kappa |x|^2}$: the quartic-tailed ring-to-center density ratio has finite supremum. The Gaussian Poincar\'e inequality and density comparison give a positive gap, not uniform in parameters.

For \eqref{eq:sextic}, write $f(y)=y(y-1)^2$ and $w(y)=e^{-\kappa f(y)-t_\kappa y}$. With fixed $0<\eta<1/4$ the two well integrals obey
\begin{align*}
 \int_0^\eta w(y)\dd y &\sim\kappa^{-1},&
 \int_{1-\eta}^{1+\eta} w(y)\dd y
 &\sim e^{-t_\kappa}\sqrt{\pi/\kappa}
   =\frac{\alpha}{(1-\alpha)\kappa}.
\end{align*}
Indeed $u=\kappa y$ in the first integral leaves limiting integrand $e^{-u}$, dominated for large $\kappa$ by $e^{-(1-\eta)^2u}$. In the second, $v=\sqrt\kappa(y-1)$ gives exponent $-(1+v/\sqrt\kappa)v^2-t_\kappa v/\sqrt\kappa$ after removing $e^{-t_\kappa}$. A constant times $e^{-(1-\eta)v^2/2}$ dominates it. The complement on a compact interval misses the zeros of $f$ and is exponentially suppressed. The tail, including any fixed polynomial weight, is exponentially suppressed because $f(y)\ge y^3/4$ for $y\ge2$ and eventually $t_\kappa\ge0$. The same integral argument with a factor $y$ yields $\E y\to\alpha$ and gives the required uniform integrability. For each fixed $\kappa$ the reversible operator conjugates by the square root of the density to $-D\Delta+|\nabla V|^2/(4D)-\Delta V/2$. This effective potential tends to $+\infty$ at infinity. Its resolvent is compact and its ground state is simple by the Dirichlet form and connectedness, giving a positive gap. The confining tails and inward radial drift ensure nonexplosion; ellipticity gives ergodicity in both models.

In either case take the compactly supported cutoff of \eqref{eq:cut}. Its residual tends to zero. The logarithmic derivative on the cutoff transitions is $O(\kappa+|t_\kappa|)$ for \eqref{eq:sextic} and $O(\kappa)$ for the mixture, while the mass there is exponentially small. The moment estimates justify $\|z-F\|\to0$ on the unbounded domain. Thus the spectral measure tends weakly to $\alpha\delta_D$. Formula \eqref{eq:sigma} gives the entropy limit, and the individual gaps give finite spectra and finite Gaussian rates by \eqref{eq:envelope}. The Fatou part of Lemma~\ref{lm:bound} now proves \eqref{eq:plane}.
\end{proof}
The tilt in \eqref{eq:sextic} matters. Without it, the ring well of width $\kappa^{-1/2}$ in $y$ outweighs the endpoint well of width $\kappa^{-1}$; their weights would not tend to the requested proportions.

\subsection{Quartic locking of a harmonic orbit}
The harmonic rather than rare-occupation construction also has a wall-free counterpart. Keep the $m$ complex coordinates and weighted rotations of Theorem~\ref{th:tube}. Define
\begin{equation}\label{eq:quart}
 U(z)=\left(\sum_{j=1}^{m}|z_j|^2-\sum_{j=1}^{m}R_j^2\right)^2
  +\sum_{j=2}^{m}\left|z_j-\frac{R_j}{R_1R_{j-1}}z_1 z_{j-1}\right|^2 .
\end{equation}
\begin{cor}[Wall-free harmonic locking]\label{cor:quartic}
With drift $-\kappa\nabla U+\omega Ax$ and noise $\sqrt{2D}\dd W$, the stationary density is proportional to $e^{-\kappa U/D}$ and
\begin{equation}\label{eq:quartlim}
 \sigma_\kappa\to\omega^2g/D,\qquad
 \liminf_{\kappa\to\infty}\G[S_\kappa]/\sigma_\kappa\ge2m .
\end{equation}
\end{cor}
\begin{proof}
We use the stiff-gradient limit of Fatkullin, Kovacic and Vanden-Eijnden \cite[Assumption~2.1, Thm.~2.2]{fat}; the preceding disk and tube proofs do not require it.

To verify its geometric hypotheses, the complex constraints in \eqref{eq:quart} recursively give $z_j=R_j(z_1/R_1)^j$. The remaining real constraint is a strictly increasing function of $|z_1|>0$ and forces $|z_1|=R_1$. Linearizing first the recursion (triangular in $z_2,\ldots,z_m$), then this radial constraint, gives real rank $2m-1$. Thus $U$ has exactly the stated compact orbit of global minima with positive normal Hessian. Rotation preserves $U$ and fixes the spectrum of its normal Hessian along the entire orbit. Its leading quartic part is at least $|z|^4$, so it confines. Laplace concentration transverse to the compact orbit gives convergence of the stationary law to uniform phase and convergence of all fixed moments, since the tails are quartic. In particular \eqref{eq:sigma} gives the first limit in \eqref{eq:quartlim}. The same compact-resolvent argument as above applies at fixed stiffness: for large $|z|$, $z\cdot\nabla U$ has a positive quartic leading term and $\Delta U=O(|z|^2)$.

Apply the cited theorem to the \emph{reversible} dynamics: mobility $I$, temperature $D$, slow potential zero, fast potential $U$, and small parameter $1/\kappa$. The smooth minimum manifold and positive normal Hessian above are precisely its local geometric hypotheses. There is no global Lipschitz hypothesis in its statement. In phase coordinates the metric is the constant $g$; the product of the positive normal Hessian eigenvalues is also constant by rotation. Thus the limiting process on the circle has generator $(D/g)\partial_\theta^2$. Its common-noise realization in each chart is the one in \cite[Eq.~(2.5)]{fat}.

Here is how to continue the ambient comparison around the circle. For initial states tending to a point of the orbit, \cite[Eq.~(2.4)]{fat} controls the supremum of the \emph{full Euclidean distance} between the pre-limit position and the coupled point on the orbit until the latter exits a compact coordinate arc. Fix a finite horizon $T$. In a chart extending angular distance $2h$ on each side of its center ($0<h<\pi/2$), restart both processes when the \emph{limiting} angle has moved distance $h$, or finish at $T$. The comparison therefore still holds at the restart, strictly inside the larger arc: the pre-limit state tends in probability to the new orbit point, including its normal coordinates. Conditional on the states there, the common future Brownian increments are fresh. The local estimate applies successively: after rotation to one chart center its error probability tends to zero along \emph{every} sequence of starting states tending to that center. This also handles random initial errors tending to zero in probability. Induction gives uniform ambient closeness through any fixed number of restarts. A continuous circle path makes only finitely many such fixed-distance traversals on $[0,T]$; letting the number tend to infinity gives uniform closeness in probability throughout $[0,T]$. In particular exit of any fixed normal tube has vanishing probability; this does not follow from one-time stationary concentration alone.

For stationary starts, couple the initial states to converge almost surely to the uniform orbit point, independently of the driving noise. Conditioning on those states and bounded convergence give the same finite-horizon result. Uniform fourth moments then give convergence of the two-time products, not merely of bounded test functions. In particular the Laplace transforms in \eqref{eq:charge} for $\omega=0$ converge for each $t\ge0$ to $R_j^2 e^{-(Dj^2/g)t}$. Positivity, convergence of the total masses and continuity at zero give weak convergence of the finite measures to $R_j^2\delta_{Dj^2/g}$ by uniqueness and continuity of Laplace transforms. The actual drive simply shifts the frequencies because the rotations commute with the reversible semigroup. Apply Lemma~\ref{lm:bound} with its lower-limit conclusion and sum over $j$. No claim about an arbitrary constraint penalty, a common gap, or a uniform stiffness at increasing $m$ enters \eqref{eq:quartlim}.
\end{proof}

\section{Finite resolution, numerical controls and scope}\label{sec:controls}
\subsection{Sampling and the short-time limit}
Suppose the planar coordinates in Theorem~\ref{th:disk} are sampled at a fixed interval $\Delta>0$. In the stiffness limit the positive-lag covariance sequence is $(\alpha/2)e^{-Dn\Delta}\rot(n\omega\Delta)$, for integers $n\ge0$. This is the covariance sequence of a Gaussian vector autoregression with matrix $M=e^{-D\Delta}\rot(\omega\Delta)$ and stationary covariance $(\alpha/2)I$. Its reverse has transition mean $M^{\mathsf T}X$ and the same innovation covariance $(\alpha/2)(1-e^{-2D\Delta})I$. The elementary relative entropy between these two conditional Gaussian laws, averaged in stationarity and divided by $\Delta$, is
\begin{equation}\label{eq:sample}
 \frac{\tr[(M-M^{\mathsf T})^{\mathsf T}(M-M^{\mathsf T})]}
 {2\Delta(1-e^{-2D\Delta})}
 =\frac{4\sin^2(\omega\Delta)}{\Delta(e^{2D\Delta}-1)} .
\end{equation}
At fixed $\alpha$, the finite-$\kappa$ lag matrices are dominated in norm by a fixed multiple of $e^{-Dn\Delta/L^2}$ by \eqref{eq:gap}. Their discrete spectral matrices therefore converge uniformly. The Gaussian autoregression has a strictly positive spectral minimum on the compact frequency circle, so the spectral ratios and their integrals converge as well. The resulting rate is independent of $\alpha$ and is positive off the aliases $\omega\Delta\in\pi\mathbb Z$. Compared even with the true \emph{continuous-time} cost, it has unbounded ratio there as $\alpha$ is chosen small followed by large stiffness. This is about exact sampled covariances, not signals with a fixed additive detector-noise floor. For a single real scalar observation the stationary spectrum is even and \eqref{eq:G} vanishes identically.

The zero-lag derivative requires a separate caution. For the raw coordinate $z=x_1+ix_2$ of every finite planar model,
\[
 \int \lambda\dd\mu_z(\lambda)=D\int|\nabla z|^2\rho\dd x=2D .
\]
The limiting disk measure instead has first moment $\alpha D$. Thus spectral weight tending to zero at high decay rates can carry a finite first moment. Differentiating the limit of the covariance at lag zero would give a wrong answer. The integration in \eqref{eq:pair} was justified by an estimate on the \emph{ratio}, not by such a derivative exchange.

\subsection{A covariance-sensitive current check}
There is useful information in the raw coordinate covariance when the physical diffusivity is known. For stationary planar additive noise with drift field $F$, current velocity $v=F-D\nabla\log\rho$, normal static reflection when present, and sufficient regularity for the stationary form identities, write $(X,Y)=(x_1,x_2)$ for the two scalar coordinates and put
\[
 j_{\rm a}=\lim_{t\downarrow0}
  \frac{\E[Y_t X_0]-\E[X_tY_0]}{t},
 \qquad r^2=X^2+Y^2 .
\]
The symmetric Dirichlet form cancels in this antisymmetric combination. The current part gives $j_{\rm a}=\int(xv_y-yv_x)\rho\dd x$; equivalently this follows by testing the weak generator on the two coordinate functions, which need only lie in the form domain. Cauchy--Schwarz therefore gives
\begin{equation}\label{eq:current}
 \sigma=\E|v|^2/D\ \ge\ \frac{j_{\rm a}^2}{D\E r^2}.
\end{equation}
The planar radial examples saturate \eqref{eq:current} since $v=\omega Jx$. In particular there is no general obstruction here to inferring a valid bound from covariance and additional knowledge of the noise model.

\subsection{Numerical checks separate from the certificates}
For a radial density with radial probability density $p(r)$, the charge-one form on amplitudes $u(r)$ is $D\int(|u'|^2+|u|^2/r^2)p(r)\dd r$. A reversible finite-volume calculation uses cells of width $h$ with masses proportional to $p(r_i)h$, face conductances proportional to $D p(r_{i+1/2})/h$ in the same normalization, and diagonal killing $D/r_i^2$. Diagonalize in mass-weighted coordinates. Squared projections of the vector $(\sqrt{m_i}\,r_i)_i$ onto the orthonormal eigenvectors give nonnegative weights, so no fit of a Gaussian trajectory or its damping constants is required. Insert these rates and weights into \eqref{eq:pair}.

Table~\ref{tab:disc} lists disk examples at $L=1.5$ and $D=\omega=1$. The true rate is obtained from the analytic component means, not an inferred force. For $W=10^5$ direct integration stopped at $W$ and the reported $\G$ adds half the following upper bound on the omitted positive tail:
\[
 \frac{8b^2}{\pi W}\bigl(1-b^2/W^2\bigr)^{-2}.
\]
This follows from \eqref{eq:envelope} with $\ell=0$ for $\nu\ge W>|b|$. It bounds frequency truncation, not radial discretization or quadrature error. Agreement upon grid refinement is a numerical check rather than a continuum enclosure.
\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{hypcap=false}
\centering
\captionof{table}{Raw-coordinate disk spectra from reversible radial discretization at $L=1.5$, $D=\omega=1$. The stiffness is $\kappa$, the ring weight is $\alpha$, and $N$ counts radial cells. Gaussian rates are tail-midpoint estimates (truncation half-width $<1.3\times10^{-5}$, excluding other errors); ratios use unrounded rates.}\label{tab:disc}
\vspace{4pt}\setlength{\tabcolsep}{8pt}\renewcommand{\arraystretch}{1.11}
\begin{tabular}{@{}rrrrrr@{}}\toprule
$\kappa$ & $\alpha$ & $N$ & $\sigma$ & $\G$ & $\G/\sigma$\\ \midrule
50 &0.50& 800&0.510000&1.9221&3.77\\
200&0.50& 800&0.502500&1.9805&3.94\\
100&0.10& 800&0.109000&1.8768&17.22\\
200&0.10& 800&0.104500&1.9382&18.55\\
200&0.10&1600&0.104500&1.9382&18.55\\
200&0.02&1600&0.024900&1.8532&74.42\\
400&0.01&1600&0.012475&1.8951&151.91\\ \bottomrule
\end{tabular}
\end{minipage}\par\medskip

\noindent\begin{minipage}{\linewidth}\captionsetup{hypcap=false}
\centering\includegraphics[width=.94\linewidth]{figures/common-grid.pdf}
\captionof{figure}{\textbf{Moderate stiffness: numerical comparison on a common grid.} Each row uses $L=1.5$, $\kappa=200$, $N=800$ and $D=\omega=1$. Circles indicate the true rate from the analytic radial mean; diamonds are the finite-volume Gaussian estimates, including half the tail bound. The printed ratios use these unrounded rates. These estimates are not the $L=2$, $\kappa=10^{12}$ certificate in Figure~\ref{fig:certificate}.}\label{fig:rates}
\end{minipage}\par\smallskip
\FloatBarrier

The $151.91$ estimate in Table~\ref{tab:disc} is not from the common grid in Figure~\ref{fig:rates}; it uses $N=1600$ and $\kappa=400$. It is not a certified continuum lower bound.

For the annular radial spring on $[0.5,1.5]$ with $R=D=\omega=1$ and $\kappa=200$, the numerical true and Gaussian rates are $1.015$ and $1.97479819$. Grids of 400 and 1,600 radial cells give Gaussian values differing by approximately $2\times10^{-9}$. Here the numerical calculation adds the leading asymptotic frequency tail rather than a certified remainder. Neither this value nor Table~\ref{tab:disc} is used to establish Proposition~\ref{prop:diskcert}. In normalization controls the rotating OU pair with damping one and rotation two gives eight, and the undriven pair gives zero. Direct Gaussian transition calculations agree with \eqref{eq:sample}. Numerical integration for \eqref{eq:sextic} tests only the stationary ring weights and second moments, not its entropy spectrum. A symbolic check tests quartic rotation invariance and the normal Hessian rank for $m=1,\ldots,4$; it does not establish the stiff diffusion limit.

The fixed-disk examples do not keep a prescribed nonzero covariance or a uniform bound on the conservative drift. Their large ratios come with small covariance amplitude and slow interwell mixing. The orbit mechanism instead uses more coordinates and tighter confinement. Neither supplies a lower noise threshold, a uniform data length, or a prescribed nonzero covariance shared by all examples. The claims concern the Gaussian surrogate, not thermodynamic entropy itself.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, and critique. Astra 6.2 assisted with manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}